\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage{iftex}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx, balance}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{newtxtext,newtxmath}
\else
  \usepackage{fontspec}
  \IfFileExists{/usr/share/fonts/opentype/urw-base35/NimbusRoman-Regular.otf}{%
    \setmainfont{NimbusRoman}[
      Path=/usr/share/fonts/opentype/urw-base35/,Extension=.otf,
      UprightFont=*-Regular,BoldFont=*-Bold,
      ItalicFont=*-Italic,BoldItalicFont=*-BoldItalic]
  }{\setmainfont{TeX Gyre Termes}}
  \usepackage{unicode-math}
\fi
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Two-layer limits for null-clock scans with hidden focusing: quantitative separation and a calibrated three-read certificate},pdfauthor={Mark Gladden},pdfsubject={C196 manuscript v0.3}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Sph}{\mathbb S^2}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\code}[1]{{\small\texttt{#1}}}

\DeclareMathOperator{\tr}{tr}
\title{Two-layer limits for null-clock scans with hidden focusing:\\quantitative separation and a calibrated three-read certificate}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{27 November 2026}
\AtBeginDocument{\lefthyphenmin=2\righthyphenmin=3}
\begin{document}
\twocolumn[{\maketitle
\begin{abstract}
An unknown focusing profile can make relative-axis alignment hard to test from angular means of a null clock. We study a controlled model with two unnormalized exponential response curves. The aligned and separated hypotheses have independent integrable multipliers, each at least one almost everywhere and each with mass at most $M$. At fixed positive strengths and minimum squared-sine separation, the gap between their two-layer response classes is of order $\exp[-\Theta(\log M\log\log M)]$ for normalized round area. The lower bound holds more generally for a fixed finite full-support measure; its proof also guarantees a discrepancy at an actual read. A smooth positive construction attains the matching logarithmic order on the sphere with one common multiplier.
In a separate exact finite-menu problem on round area with no prescribed mass ceiling, alignment is identifiable for every admissible nuisance precisely when three distinct controls have the same total strength. The centered triple gives an explicit positive-square margin under a stated projection law, with deterministic absolute-error thresholds. Lean covers the lower bound, the actual-read statement and the centered certificate under their respective assumptions; the matching construction and finite-menu converse are analytic. The optical interpretation requires registered reset and gap access and compatible characteristic data. It is not an identifiability claim for a single cap.
\end{abstract}
\vspace{0.6em}
\begin{center}\footnotesize Formal scope and analytic dependencies are specified in Section~\ref{sec:formal}.\end{center}
\vspace{0.6em}}]

\section{Introduction}\label{sec:intro}
Consider two shear packets whose energy profiles depend only on their unoriented axes. A hidden region between them produces a positive angular multiplier. Write $x$ for the strength remaining in the first packet after a reset and $s$ for the strength accumulated in the second at a read. We compare exterior scans, which vary $x$ with only $s=0$ or $s=b$ available, with a calibrated design that can also access an intermediate downstream level.

Our starting point is Chandrasekaran's generatorwise affine-clock normalization~\cite[Sec.~3.2, Eqs.~(3.25)--(3.28)]{Chandrasekaran2026}. The resets and gap slopes used here are additional measurements, not consequences of access to a single cap. The main result is a matching logarithmic-order distance between the two positive spherical response classes, allowing independently varying unknown profiles in the lower bound and attaining the matching upper order with one common smooth positive profile. The lower theorem applies to a broader measure class and gives an actual-read corollary. The upper construction requires a regular angular chart and a positive lift of a signed moment correction.

For a fixed finite menu without a prescribed nuisance budget, the useful additional control is characterized exactly: three readings with equal total strength are necessary and sufficient for exact separation for every admissible pair of smooth positive multipliers. A centered triple gives an explicit angular margin. Table~\ref{tab:acquisition} separates the relevant data, budgets and hypotheses.

Several ingredients have established antecedents. The positive moment geometry studied by di Dio and Schm\"udgen~\cite[Definition~5, Lemma~8, Proposition~24]{diDioSchmuedgen2022} explains why finite integral data admit positive dual tests and flexible representing measures. Bourguiba and Karoui~\cite[Sec.~3, Theorem~1, Eq.~(25)]{BourguibaKaroui2018} establish superexponential spectral decay for a finite bilateral Laplace operator. Batenkov, Demanet and Mhaskar~\cite[Theorems~2.1--2.2]{BatenkovDemanetMhaskar2019} also obtain related logarithmic degree scales in weighted entire-function extrapolation. These results explain general mechanisms; their statements do not supply the present distance between positive spherical-weight classes or its common-weight construction. Gerth et al.~\cite[Sec.~7.1, Theorem~1 and Proposition~13; Sec.~7.2, Theorem~2]{GerthEtAl2021} also show why stability for an entire inverse problem and for one selected functional must be distinguished. The error norm, prior class, and objective in that work differ from ours. Lederman and Steinerberger~\cite[Secs.~2.1--2.2, Theorems~1--2]{LedermanSteinerberger2017} give derivative-controlled $L^2$ lower bounds for a truncated Laplace transform and its adjoint, linking a finite interval with a half-line. Their norms and priors differ from our finite-interval absolute sup norm and separate mass ceilings.

\section{Two layers and the one-sided bounds}\label{sec:model}
\subsection{Fixed geometry and independent profiles}
Use the coordinate sphere
\begin{equation}\label{eq:shapes}
\begin{aligned}
\Sph&=\{y\in\R^3:y_1^2+y_2^2+y_3^2=1\},\\
F(y)&=(1-y_1^2)^2,\\
G_\theta(y)&=\bigl[1-(\cos\theta\,y_1+\sin\theta\,y_2)^2\bigr]^2.
\end{aligned}
\end{equation}
Thus the first axis is fixed and the second lies in the fixed coordinate plane. Write $z=\cos^2\theta$. Alignment means $z=1$, including reversal of the axis. Both energy functions take values in $[0,1]$. The coordinate choice is part of the formal model. With a non-rotational measure we do not assert uniformity over arbitrary changes of that frame.

Fix a finite Borel measure $\mu$ on $\Sph$ that gives positive mass to every nonempty open subset. It need not have a density or total mass one. Fix $a,b>0$, where $[0,a]$ is the upstream read range and $b$ is the downstream layer strength. For $i=0,1$ let
\begin{equation}\label{eq:profiles}
 w_i\in L^1(\mu),\qquad w_i\ge1\quad\mu\text{-a.e.},\qquad
 \int w_i\dd\mu\le M.
\end{equation}
These are two independently quantified profiles, not one common nuisance imposed on both hypotheses. They are allowed to coincide. The cap applies to each integral separately. The admissible class is nonempty exactly when $M\ge\mu(\Sph)$, since $w_i=1$ is then allowed.

The aligned model has data $(A_0,B_0)$ and the alternative has $(A_1,B_1)$, where, for $0\le x\le a$,
\begin{equation}\label{eq:layers}
\begin{aligned}
A_i(x)&=\int w_i e^{xF}\dd\mu,\qquad i=0,1,\\
B_0(x)&=\int w_0 e^{(x+b)F}\dd\mu,\\
B_1(x)&=\int w_1 e^{xF+bG_\theta}\dd\mu.
\end{aligned}
\end{equation}
All four integrals exist. Define their absolute data distance by
\begin{equation}\label{eq:distance}
\mathcal E_\mu(w_0,w_1,\theta)
=\max\{\norm{A_1-A_0}_\infty,\norm{B_1-B_0}_\infty\},
\end{equation}
with both suprema over $[0,a]$. An error envelope $\varepsilon$ means that each of the two absolute differences is at most $\varepsilon$ at every $x$. This is the formal predicate \code{DataClose}. For fixed $a,b,\mu$ and minimum squared-sine separation $d$, the class gap $\Delta_\mu(M;d)$ is the infimum of \eqref{eq:distance} over the two admissible profiles and alternative angles. A lower bound on every envelope therefore bounds this gap from below.

The readings in \eqref{eq:layers} are \emph{unnormalized}. In particular, $A_i(0)=\int w_i\dd\mu$ retains the multiplier mass. Dividing a curve by its unknown mass changes the problem. A bound on the integral of $w_i$ is also different from a bound on the integral of $\log w_i$, a curvature norm, or gravitational energy. If $M$ is inferred from a noisy zero-control reading, use an upper error bound on each mass rather than the measured central value.

\subsection{Quantitative lower bound and actual read}
\begin{theorem}[Bounded-budget continuum obstruction]\label{thm:lower}
Fix $\mu$ as above, $a,b>0$, and $0<d\le1$. There are constants $C>0$ and $M_0>1$, depending on these fixed data, such that for every $M\ge M_0$, every $\theta$ satisfying
\begin{equation}\label{eq:separation}
1-\cos^2\theta\ge d,
\end{equation}
and every pair of profiles satisfying \eqref{eq:profiles}, every uniform absolute envelope on the two curves satisfies
\begin{equation}\label{eq:lower}
\varepsilon\ \ge\ \exp[-C\log M\log\log M].
\end{equation}
\end{theorem}
The constants are selected before the budget, alternative angle, two profiles, and envelope. No smoothness or pointwise upper bound is imposed on the profiles. No uniformity is asserted as $a$, $b$, or $d$ tends to zero, or as the measure changes. This is the statement checked by \code{VenRate.lower\_masking\_rate}.

\begin{corollary}[Actual-read witness]\label{thm:witness}
For the same fixed data, there are $C_{\mathrm w}>0$ and $M_{\mathrm w}>1$ such that every admissible $M\ge M_{\mathrm w}$, angle, and pair of profiles has some $x\in[0,a]$ for which
\begin{equation}\label{eq:witness}
\begin{split}
|A_1(x)-A_0(x)|&>r_{\mathrm w}(M)\quad\text{or}\\
|B_1(x)-B_0(x)|&>r_{\mathrm w}(M),\\
r_{\mathrm w}(M)&=\exp[-C_{\mathrm w}\log M\log\log M].
\end{split}
\end{equation}
\end{corollary}
This has the separate exported declaration \code{VenRate.\allowbreak lower\_masking\_witness}. Its strict inequality can use $C_{\mathrm w}=C+1$ and $M_{\mathrm w}=\max\{M_0,e^2\}$. The control is an actual member of the allowed interval. The statement does not prescribe a single control that works for every pair, and it is not a reconstruction algorithm.

The envelope $\varepsilon$ compares two exact models. A per-model error tolerance $\eta$ describes a different quantity, namely the allowed distance from the exact data to one observed transcript. Section~\ref{sec:upper} relates both to the class gap.

\section{From finite differences to the rate}\label{sec:proof}
We give the proof in the form used by the canonical lower modules. The analytic derivation can use a shrinking spherical cap with a known area asymptotic. The formal proof instead uses the positive mass of one fixed inner cap; this permits the more general measure in Section~\ref{sec:model}.

\begin{lemma}[Finite layer separation]\label{lem:finite}
Fix $\mu$, $d$, and $b$ as in Theorem~\ref{thm:lower}. There are $c_0,K_0,J_0>0$ and $0<R_0<T_0<1$, independent of the sampling degree, profiles, budget, alternative angle, and read range, such that the following holds. If $k\in\N$, $0<h\le1$, $kh\le a$, the profiles satisfy \eqref{eq:profiles}, the angle satisfies \eqref{eq:separation}, and the two curves have envelope $\varepsilon$ on $[0,a]$, then
\begin{equation}\label{eq:finite}
c_0T_0^k\le K_0 M R_0^k+J_0(1+1/h)^k\varepsilon.
\end{equation}
\end{lemma}
It is checked as \code{VenRate.finite\_layer\_separation}. Its hypothesis is the continuum envelope; its proof consumes only the grid $0,h,\ldots,kh$.

\subsection{A uniform geometric gap near the poles}
Put $\alpha=d/8$ and $\delta=\alpha^4$. The elementary sphere inequality checked in \code{cap\_separation} is
\begin{equation}\label{eq:cap}
F(y)\le\delta\quad\Longrightarrow\quad G_\theta(y)\ge\alpha^2
\end{equation}
whenever \eqref{eq:separation} holds. For completeness, $F\le\alpha^4$ gives $|y_2|\le\alpha$ and $|y_1|\le1$. The separation assumption implies $|\cos\theta|\le1-2\alpha$. Hence the absolute second-axis projection is at most $1-\alpha$, which gives \eqref{eq:cap}. This choice is deliberately conservative.

Define positive constants
\begin{equation}\label{eq:tiltconstants}
\begin{aligned}
\ell&=e^{b\delta},& u&=e^{b\alpha^2},\\
\tau&=(u+\ell)/2,& g&=(u-\ell)/2,\\
B_*&=e^b+\tau.
\end{aligned}
\end{equation}
Because $0<\delta<\alpha^2<1$, $g>0$. The signed density
\begin{equation}\label{eq:density}
V=w_1(e^{bG_\theta}-\tau)+w_0(\tau-e^{bF})
\end{equation}
satisfies, almost everywhere,
\begin{equation}\label{eq:densitybounds}
V\ge-B_*(w_0+w_1),\qquad F\le\delta\ \Longrightarrow\ V\ge g.
\end{equation}
In the cap, both brackets have the desired sign. The argument therefore allows unrelated profiles, rather than relying on cancellation of a shared multiplier. Full support gives
\begin{equation}\label{eq:capmass}
m_*:=\mu\{F<\delta/4\}>0.
\end{equation}
No cap-area formula or lower density bound for $\mu$ is used.

\subsection{An exact filter made from actual reads}
For $0<h\le1$ and $0\le t\le1$, set
\begin{equation}\label{eq:filter}
p_h(t)=1-\frac{e^{ht}-1}{2h}.
\end{equation}
The elementary exponential bounds for $0\le ht\le1$ yield
\begin{equation}\label{eq:filterbounds}
0\le1-t\le p_h(t)\le1-t/2\le1.
\end{equation}
The filtered discrepancy is
\begin{equation}\label{eq:filtered}
I_k=\int V(y)p_h(F(y))^k\dd\mu(y).
\end{equation}
Write $D(x)=B_1(x)-B_0(x)-\tau[A_1(x)-A_0(x)]$. Binomial expansion gives the exact finite identity
\begin{equation}\label{eq:coefficients}
\begin{aligned}
I_k&=\sum_{j=0}^k q_{k,j}D(jh),\\
q_{k,j}&=(-1)^j\binom kj
\left(1+\frac1{2h}\right)^{k-j}\left(\frac1{2h}\right)^j,\\
\sum_{j=0}^k|q_{k,j}|&=(1+1/h)^k.
\end{aligned}
\end{equation}
All grid controls lie in $[0,a]$ when $kh\le a$. Thus a continuum envelope implies
\begin{equation}\label{eq:amplification}
|I_k|\le(1+\tau)(1+1/h)^k\varepsilon.
\end{equation}
The coefficient norm is the amplification of absolute read error. It becomes large as the filter becomes more localized.

\subsection{The inner cap defeats the budgeted tail}
On $\{F<\delta/4\}$, the integrand in \eqref{eq:filtered} is at least $g(1-\delta/4)^k$. On the remainder of $\{F\le\delta\}$ it is nonnegative. Outside that cap, \eqref{eq:densitybounds} and \eqref{eq:filterbounds} control its negative part. Since each mass is at most $M$,
\begin{equation}\label{eq:poleintegral}
I_k\ge m_*g(1-\delta/4)^k-2B_*M(1-\delta/2)^k.
\end{equation}
Taking
\begin{equation}\label{eq:finiteconstants}
\begin{aligned}
c_0&=m_*g,& K_0&=2B_*,& J_0&=1+\tau,\\
T_0&=1-\delta/4,& R_0&=1-\delta/2
\end{aligned}
\end{equation}
and combining \eqref{eq:amplification} with \eqref{eq:poleintegral} proves Lemma~\ref{lem:finite}. The two individual caps enter through $\int(w_0+w_1)\dd\mu\le2M$. The positivity floor enters through the inner cap, not through a normalization of the total mass.

\subsection{Choice of degree and the witness}
Let $D_* = \log(T_0/R_0)>0$ and $m=\min\{a,1\}$. For sufficiently large $M$, choose
\begin{equation}\label{eq:kchoice}
k=\left\lceil\frac{2\log M}{D_*}\right\rceil,\qquad h=m/k.
\end{equation}
Then $0<h\le1$ and $kh\le a$. Moreover,
\begin{equation}\label{eq:tailsmall}
\frac{K_0MR_0^k}{c_0T_0^k}
\le\frac{K_0}{c_0M}\le\frac12
\end{equation}
after increasing the threshold. Lemma~\ref{lem:finite} consequently gives
\begin{equation}\label{eq:directlower}
\varepsilon\ge\frac{c_0}{2J_0}
\frac{T_0^k}{(1+k/m)^k}.
\end{equation}
Here $k=O(\log M)$ and $\log(1+k/m)=O(\log\log M)$, with constants depending only on the fixed data. Taking logarithms proves Theorem~\ref{thm:lower}. Appendix~\ref{app:constants} records an explicit choice matching the formal proof.

The same predetermined grid $0,h,\ldots,kh$ suffices on both layers for all angles and profiles at fixed $M,a,b,d,\mu$. Indeed, \eqref{eq:amplification} and \eqref{eq:directlower} use only the grid: if every difference there were at most $r_{\mathrm w}(M)$, that strict smaller threshold would contradict \eqref{eq:directlower} with the constants of Theorem~\ref{thm:lower}. The detecting index and layer may depend on the pair. This is an analytic reading of the proof, not the literal conclusion of the exported Corollary~\ref{thm:witness}, which returns an interval point. It is neither an angle-reconstruction algorithm nor a claim of well-conditioned detection.

\section{Three calibrated readings}\label{sec:split}
The three-read theorem has a separate reduced model. We state its projection assumptions explicitly rather than silently identifying its measure with the arbitrary $\mu$ above.

\subsection{Projection law and the positive square}
Let $(\Omega,\nu)$ be a probability space with real functions $A,B$ and a parameter $c$ satisfying $c^2\le1$. Put $E(q)=(1-q^2)^2$. Assume that for every $u,v\in\R$ and $k=2,3,4$, the integrand below is integrable and
\begin{equation}\label{eq:projectionlaw}
\int (uA+vB)^{2k}\dd\nu
=\frac{(u^2+2uvc+v^2)^k}{2k+1}.
\end{equation}
This is the assumption \code{AxisProjectionLaw}. Let $w\ge1$ pointwise and $t>0$. Assume that all three integrands defining
\begin{equation}\label{eq:splitclock}
K(x,s)=\int w e^{xE(A)+sE(B)}\dd\nu
\end{equation}
at $(2t,0),(t,t),(0,2t)$ are integrable. Define
\begin{equation}\label{eq:splitcontrast}
D_t=K(2t,0)-2K(t,t)+K(0,2t).
\end{equation}
Here the same profile and angular weighting are used for all three readings on a given face.

\begin{theorem}[Calibrated three-read certificate]\label{thm:split}
Under these hypotheses,
\begin{equation}\label{eq:margin}
\begin{aligned}
D_t&=\int w\bigl(e^{tE(A)}-e^{tE(B)}\bigr)^2\dd\nu,\\
D_t&\ge\frac{16t^2}{315}(1-c^2)(7+c^2)=:\mathfrak m(t,c),\\
D_t=0&\quad\Longleftrightarrow\quad c^2=1.
\end{aligned}
\end{equation}
For $\varepsilon\ge0$ and readings $\widehat K_i$ each within absolute error $\varepsilon$ of the corresponding exact value, their contrast $\widehat D_t$ satisfies
\begin{equation}\label{eq:readerror}
|\widehat D_t-D_t|\le4\varepsilon.
\end{equation}
Consequently $\widehat D_t>4\varepsilon$ certifies $c^2\ne1$, and $\mathfrak m(t,c)>8\varepsilon$ guarantees this certification under every allowed set of errors.
\end{theorem}
The exported \code{VenSplit.split\_certificate} uses the square-integral identity proved by the private helper \code{integral\_split}. The reading-error bound is also exported as \code{VenSplit.\allowbreak reading\_error}. Errors can be correlated and need no probabilistic noise law.

\begin{proof}
Expanding the pointwise square gives the first identity. Polarization of the fourth, sixth, and eighth moments in \eqref{eq:projectionlaw} gives
\begin{equation}\label{eq:mismatch}
\int\bigl(E(A)-E(B)\bigr)^2\dd\nu
=\frac{16}{315}(1-c^2)(7+c^2).
\end{equation}
For nonnegative $r,s$, $|e^{tr}-e^{ts}|\ge t|r-s|$. The floor $w\ge1$ therefore gives the margin. If $c^2=1$, the nonnegative mismatch in \eqref{eq:mismatch} vanishes almost everywhere, and so does the square. The converse follows from the strictly positive margin when $c^2<1$. Finally, the absolute coefficient sum of $(1,-2,1)$ is four. The two error conclusions follow from \eqref{eq:readerror} and the margin.
\end{proof}

The square is a standard identity for the partition function $Z$ with base measure $w\,\nu$. The unscaled midpoint Jensen gap of $Z$ is $D_t/2$, so Nielsen's scaled $\alpha$-divergence at $\alpha=1/2$ is $2D_t$~\cite[Sec.~4, Proposition~5]{Nielsen2024}. The particular controls, projection moments, angular margin and read-error bounds give its role here.

For normalized round area, $A=n\cdot y$, $B=m\cdot y$, and $c=n\cdot m$ have the required projection law: if $un+vm\ne0$, rotate it to the polar axis and use that normalized round area is uniform in height on $[-1,1]$. The zero vector gives the degenerate zero projection. The supporting Lean declaration \code{projectionLaw\_of\_uniform} proves the implication from a supplied \code{UniformProjection}, including its almost-everywhere measurability and pushforward-law premises, to \eqref{eq:projectionlaw}. The packet does not identify a particular Mathlib surface measure with this uniform-height law. The spherical specialization is therefore a stated analytic bridge, while Theorem~\ref{thm:split} is formally checked in the reduced model.

\begin{figure*}[t]
\centering\includegraphics[width=0.92\textwidth]{control_geometry.pdf}
\caption{Control access, illustrated for $a=b=2t$. Left: two exterior layers provide every $x$ along $s=0$ and $s=b$. The lower-bound proof uses a finite grid on these curves. Right: the calibrated square uses $(2t,0),(t,t),(0,2t)$ on the line $x+s=2t$, including the interior downstream level $s=t$. These are acquisition diagrams, not simulated response values. A third reading at an arbitrary control does not give the same square.}\label{fig:controls}
\end{figure*}

\subsection{Calibration, error units, and interpretation}
In the sphere experiment, the centered design requires $2t\le\min\{a,b\}$ and actual access to its three levels, not merely to the bounding rectangle. If $a\ge b$, a designed blank at accumulated strength $b/2$ permits $t=b/2$ with the exterior levels, for example by using two returning subpulses of strength $b/2$ each. An unsplit packet need not have this blank. If $b>a$, a single intermediate blank need not suffice for a triple using both original exterior levels. Additional gaps or a different selected packet can be required. Figure~\ref{fig:controls} uses the equal-strength case only.

The certificate assumes calibrated strength coordinates. In the bounded spherical model, a strength error with $|\Delta x|+|\Delta s|\le\delta$ multiplies the pointwise kernel by a factor between $e^{-\delta}$ and $e^\delta$. If $K'$ is the exact shifted-strength value and $|\widehat K-K'|\le\varepsilon_i$, then $|K-K'|\le(e^\delta-1)K'$. One adds to the read tolerance $\varepsilon_i$ the conservative absolute allowance
\begin{equation}\label{eq:calibrationerror}
(e^\delta-1)(|\widehat K|+\varepsilon_i).
\end{equation}
For unequal reading tolerances $e_0,e_1,e_2$, use $e_0+2e_1+e_2$ in place of $4\varepsilon$. Thus the ideal margin is independent of $M$, whereas a calibration-induced absolute error can grow with the signal height. This does not control relative error or extend strength-error estimates to the abstract projection model. The calibration allowance, unequal-error extension, and raw-gap conversion in Section~\ref{sec:physical} are analytic error deductions, outside the exported \code{split\_certificate} statement.

At fixed $t$, the margin is proportional to $1-c^2$ near alignment. For the unoriented angle $\vartheta=\arccos|c|$, this yields a sufficient near-alignment testing scale of order $\sqrt\varepsilon$. A nonrejection does not establish equality, and the three values do not reconstruct every nonaligned angle in an unrestricted background. The theorem distinguishes the specified energy shapes; it does not determine general tensor polarization, phase, or axis sign.

\begin{table*}[t]
\centering\small
\caption{Acquisition and hypothesis boundaries. In the null-face model, a read in any row is a calibrated mean gap slope, generally formed from two endpoint clock values.}\label{tab:acquisition}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.16\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Result & Available data & Fixed assumptions and nuisance & What is established \\
\midrule
Two-layer lower bound & $A(x),B(x)$ for $x\in[0,a]$, with downstream strengths $0,b$ & Fixed finite full-support $\mu$; $a,b>0$, $0<d\le1$; independent $w_0,w_1\ge1$ a.e.; each mass $\le M$ & Formal continuum envelope obstruction and an actual-read witness; absolute, unnormalized discrepancies \\
\addlinespace
Three-read certificate & $(2t,0),(t,t),(0,2t)$ with calibrated levels and common registration & Probability space; projection law \eqref{eq:projectionlaw}; one $w\ge1$ across all three reads; integrability; deterministic error bounds & Formal positive square and explicit $4\varepsilon/8\varepsilon$ thresholds in the reduced model \\
\addlinespace
Matching upper construction & Same two exterior curves as the first row & Normalized smooth round area; fixed nonaligned axes; regular sign strips; one common smooth $2\le w\le M$ & Analytic matching logarithmic order; the positive spherical lift is not formally checked \\
\addlinespace
Exact aligned-boundary classification & Fixed list of distinct calibrated pairs; reads are exact & Normalized round area; smooth independently chosen nuisance between hypotheses; no prescribed mass cap & Analytic: a repeated total must occur at three distinct positions \\
\addlinespace
Local finite-menu masking & Any fixed finite list of distinct $(x_i,s_i)$ & Fixed full-support finite measure; nonaligned reference; constant reference multiplier $>1$; nearby angle & Formal exact matching near that nonaligned reference; no aligned-boundary classification \\
\bottomrule
\end{tabularx}
\end{table*}

\section{An analytic matching construction}\label{sec:upper}
We now change the measure assumption to normalized round area $\sigma=\mathrm d\Omega/(4\pi)$. This section gives an analytic result, not a second conclusion of Theorem~\ref{thm:lower}.

\begin{proposition}[Smooth common-profile upper bound; analytic]\label{prop:upper}
Fix $a,b>0$ and one nonaligned angle $\theta$ in \eqref{eq:shapes}. There are $c_1>0$ and $M_1>1$ such that, for every $M\ge M_1$, a smooth multiplier $w_M$ on $\Sph$ satisfies $2\le w_M\le M$ and
\begin{equation}\label{eq:upper}
\mathcal E_\sigma(w_M,w_M,\theta)
\le\exp[-c_1\log M\log\log M].
\end{equation}
The constants may depend on the fixed angle, strengths, and the fixed regular chart used in the construction.
\end{proposition}
The pointwise bound gives the individual integral budgets because $\sigma$ is a probability measure. The result allows the same profile in both hypotheses; it does not require that stronger coupling in the lower theorem.

The construction cancels finitely many moments of
$q=e^{bG_\theta}-e^{bF}$. A regular image patch of $(F,G_\theta)$ contains strips with both signs of $q$ above a common interval of $F$. Smooth nonnegative angular additions on these two strips realize opposite signs of a prescribed height density. A finite-dimensional polynomial correction has exponentially bounded cost in its degree $k$. A positive offset on both strips then makes the actual multiplier positive without spoiling the signed correction. The remaining exponential-kernel tail is at most
\begin{equation}\label{eq:tailupper}
C_3^{k+1}\norm q_\infty e^a\frac{a^{k+1}}{(k+1)!},
\end{equation}
while $w_k\le C_3^{k+1}$. Choosing $k$ proportional to $\log M$ proves \eqref{eq:upper}. Appendix~\ref{app:upper} supplies the lift and budget details, including the chart Jacobian.

For normalized round area the class gap introduced in Section~\ref{sec:model} is
\begin{equation}\label{eq:Delta}
\Delta_\sigma(M;d)=\inf\mathcal E_\sigma(w_0,w_1,\theta),
\end{equation}
where the infimum uses \eqref{eq:profiles} and \eqref{eq:separation}. At fixed $a,b,d$, combining the lower theorem with Proposition~\ref{prop:upper} at one fixed admissible angle gives, for large $M$,
\begin{equation}\label{eq:twosided}
e^{-C\log M\log\log M}\le\Delta_\sigma(M;d)
\le e^{-c\log M\log\log M}.
\end{equation}
This holds both for the broad admissible class and for the smooth subclass: the lower is uniform over the broad class, and the same smooth hard pair is admissible in both. The result is sharp in logarithmic order, not in the leading constant, and does not describe a joint $d\to0$ limit. It combines the formal lower theorem with an analytic smooth upper bound. If $2\eta<\Delta_\sigma(M;d)$, no observed pair of curves can be within absolute sup-norm error $\eta$ of both hypotheses. A hard pair at distance at most $2\eta$ allows its midpoint as a common noisy observation in that norm. All these errors are absolute and unnormalized.

The upper proof uses smooth positive area density on a regular patch. A general finite full-support measure can be singular, so Proposition~\ref{prop:upper} is not asserted for the entire measure class of Theorem~\ref{thm:lower}. Each increasing-budget example is smooth, but the family has no uniform derivative, curvature, or radial-bandwidth bound.

\section{What a finite menu leaves unresolved}\label{sec:finite_menu}
The centered three-read certificate belongs to a more general classification for exact fixed menus, not for adaptively selected or noisy reads.

\begin{proposition}[Alignment in a fixed finite menu; analytic]\label{prop:exactmenu}
On normalized round area, fix finitely many distinct calibrated pairs $(x_i,s_i)$. Allow each model an independently chosen smooth multiplier strictly greater than one, with no prescribed mass ceiling. Exact readings separate the aligned and nonaligned models for every such pair of nuisances if and only if at least three distinct positions have the same total $x_i+s_i$. If this condition fails, for every fixed nonaligned angle there are two such multipliers with identical finite transcripts.
\end{proposition}

\begin{proof}
On a line of fixed total $r$, $K(r-s,s)$ is constant on an aligned face. Its second derivative on an alternative integrates $w e^{(r-s)F+sG_\theta}(G_\theta-F)^2$ and is strictly positive, since the shapes differ on an open spherical patch. Strict convexity precludes three equal readings at distinct positions on this line.

Conversely, start with weight two on each face and permit independent smooth nonnegative additions. The attainable corrections to the alternative-minus-aligned transcript form a convex cone. A polar vector $\lambda$ (with sign chosen for nonnegativity on that cone) gives
\[
P(T,U)=\sum_i\lambda_i e^{x_i T+s_i U}.
\]
Localized smooth bumps force $P\ge0$ on the alternative image and $P(T,T)\le0$ on the aligned image. The regular $(F,G_\theta)$ chart in Appendix~\ref{app:upper} contains an interior diagonal interval common to both images. Hence both $P(T,T)$ and $\partial_U P(T,T)$ vanish there. Independence of $e^{rT}$ for distinct totals $r$ gives two constraints in each group:
\[
\sum_{x_i+s_i=r}\lambda_i=0,\qquad
\sum_{x_i+s_i=r}s_i\lambda_i=0.
\]
If each group has at most two positions, distinct $s_i$ within a group force every coefficient to vanish. A trivial polar makes the cone dense in finite-dimensional data space. It is the whole space: approximate the vertices of a simplex strictly surrounding a prescribed target by cone elements and use convexity. In particular the initial difference can be canceled exactly by smooth additions, not just approximated by atomic measures.
\end{proof}

This is exact separation, not a uniform positive gap as the alternative angle tends to alignment. The centered equal-total triple is the case with a positive-square contrast and the quantified tolerance of Section~\ref{sec:split}. The next result concerns a different question: determining a continuous angle locally away from alignment, with the starting weight and measure fixed.

\begin{proposition}[Local masking at a nonaligned reference]\label{prop:local}
Fix a finite full-support measure $\mu$ on $\Sph$, distinct control pairs $(x_i,s_i)$, a reference angle $\theta_0$ with $\sin\theta_0\ne0$, and a constant $w_*>1$. For every $\theta$ in a sufficiently small neighborhood of $\theta_0$, there is a multiplier
\begin{equation}\label{eq:localweight}
w_\theta(y)=w_*+\sum_j\lambda_j
e^{x_jF(y)+s_jG_\theta(y)}>1
\end{equation}
such that every selected integral at $(\theta,w_\theta)$ equals its reference integral at $(\theta_0,w_*)$.
\end{proposition}
This is \code{VenMask.\allowbreak sphere\_local\_masking}. The map $(F,G_{\theta_0})$ has an open image patch. Distinct exponential kernels are linearly independent there, so their Gram matrix is positive definite under full support. Solving the finite Gram system matches the reference integrals. The correction coefficients tend to zero at $\theta_0$, preserving the strict positivity floor. This covers orthogonality as a nonaligned reference through the signed-angle coordinate.

The proposition does not start from alignment, does not fix a separated-angle distance in advance, and does not match the complete continuum. Its local alternatives may approach the reference arbitrarily closely. It therefore neither contradicts Theorem~\ref{thm:lower} nor supplies the analytic aligned-boundary finite-design classification. Proposition~\ref{prop:exactmenu} supplies that classification under its separate hypotheses. It does not impose a prescribed mass bound on a spoofing profile.

\section{Conditional null-face interpretation}\label{sec:physical}
The integral problem can be motivated by the classical optical data of a finite expanding null face. This interpretation requires more than the abstract measure hypotheses, and is kept separate from the formal results.

Ciambelli, Freidel and Leigh define a geometric dressing time and, where expansion is nonzero, use areal time and an exponential of integrated focusing~\cite[Sec.~5.1, Eqs.~(146)--(154)]{CiambelliFreidelLeigh2024}. Their construction is not the reset-and-gap acquisition studied here. We start with Chandrasekaran's normalization of each affine duration by its initial radial slope, followed by an average with terminal-radius weights~\cite[Sec.~3.2, Eqs.~(3.25)--(3.28)]{Chandrasekaran2026}. Adopt fixed generator labels, constant terminal radius $R$, normalized reference round area, and density coordinate $v=\rho/R$. Let $u$ be an affine parameter along each generator and $p=\partial_u\rho>0$ its radial derivative; the null expansion is $\operatorname{tr}\chi=2p/\rho$. For accumulated focusing $X$, the optical equations give
\begin{equation}\label{eq:physicalclock}
\begin{aligned}
p(v,y)&=p_0(y)e^{-X(v,y)},\\
D_{rv}(y)&=p(r,y)[u(v,y)-u(r,y)]\\
&=R\int_r^v e^{X(\ell,y)-X(r,y)}\dd\ell.
\end{aligned}
\end{equation}
Reset at $r$ in the first packet or at its end. Its remaining calibrated strength $x$ is the tail integral of that packet's radial strength density and ranges continuously from $a$ to zero. A chosen shear-free gap $[v_1,v_2]$ is after the hidden pulses; $s$ is the downstream strength accumulated at that blank. At both endpoints,
$X(v_i,y)-X(r,y)=xF(y)+\log w(y)+sG_\theta(y)$.
Use the same reset and angular registration for both means. Both cuts have angularly constant radius $Rv_i$, so their normalized terminal weights reduce to the same round reference measure. Apply $p(r,y)$ on each ray before averaging, not to a separately averaged duration. Dividing the difference of the two means by $R(v_2-v_1)$ gives $K(x,s)$. This requires registered cut access and reset slopes beyond the single-cap observable of (3.27)--(3.28). The cuts are not assumed to be simultaneous in affine time or intrinsically round.

The analytic realization uses disjoint returning conformal pulses with fixed angular tensor in each pulse. Write $\gamma$ for the reference round metric and
$T_n=\sqrt2[(\mathrm d(n\cdot y)\otimes\mathrm d(n\cdot y))^{\rm TF}]^\sharp$,
where the trace-free part uses $\gamma$ and $\sharp$ raises one index with $\gamma$ to form a $\gamma$-self-adjoint endomorphism. Then $\tr T_n^2=F_n=(1-(n\cdot y)^2)^2$. The vacuum focusing convention in \eqref{eq:physicalclock} gives
\begin{equation}\label{eq:focusing}
\partial_v X=\frac{v}{8}\tr\big[(\bar q^{-1}\partial_v\bar q)^2\big].
\end{equation}
For a returning packet $\bar q=\gamma\exp(2\lambda f(v)T_n)$ with amplitude $\lambda$, the logarithmic derivative is $2\lambda f'(v)T_n$. Its focusing increment is $(\lambda^2/2)F_n\int v(f')^2\dd v$. Disjoint radial supports and return to the same reference metric make the increments additive without requiring the angular tensors of different pulses to commute. For a smooth $w>1$, choose two nonparallel auxiliary axes $k,l$. Since $F_k+F_l>0$ everywhere, multiply their tensors by
\begin{equation}\label{eq:middle}
\left(\frac{\log w}{F_k+F_l}\right)^{1/2}
\end{equation}
and use two disjoint returning pulses, each with unit radial focusing strength. Their increments add to $\log w$. This is the supplied classical construction for strictly positive log-focusing; it does not assert smooth realizability of every measurable profile allowed by the lower theorem or every nonnegative logarithm with arbitrary zeros. The clean $w=1$ case is separate.

For the characteristic initial data, take the two sheets to meet on an upstream packet-free cut $v=v_{\mathrm{in}}>0$, separate from the terminal cut defining $R$. On the modeled sheet integrate $\mathrm du/\mathrm dv=R/p>0$ forward from this initial corner. The cut metric is $\rho^2\bar q$ and $\chi=\tfrac12\partial_u(\rho^2\bar q)$. After the final packet, $\bar q$ is round and $X$ is constant on a trailing blank. Extend these data \emph{forward} from that blank: $p$ stays positive and the angular labels are compact, so for each fixed smooth profile all rays reach one finite affine endpoint beyond the latest modeled arrival. The short transverse sheet from the initial corner can be shear-free with compatible initial expansion, keeping its affine radius positive. For a vacuum collar the two sheets must supply a common positive corner metric, both compatible null second fundamental forms and corner torsion, and satisfy metric transport and Raychaudhuri on the sheets. Under Luk's regular-data hypotheses~\cite[Sec.~2.3, Definitions~1--2 and Eqs.~(8)--(11); Sec.~2.5, Theorem~2]{Luk2012}, this gives a local vacuum collar for the fixed profile. It does not prescribe a common collar width or exterior for the increasing-budget family, or realize a global diamond.

For raw endpoint means each accurate to $\eta$, a gap of fixed density width $v_2-v_1$ gives slope tolerance at most $2\eta/[R(v_2-v_1)]$, before calibration errors. Thus ``three readings'' counts derived slopes, not all raw samples, calibrations, or reset operations. The formal packet contains no Einstein evolution or instrument model. The ordered quantum clock and its domains in the source paper are separate objects~\cite[Sec.~4.3, Eqs.~(4.26)--(4.27) and App.~C.2]{Chandrasekaran2026}; the results here establish no quantum probability contrast or experimental prediction.

\section{Scope of formal verification}\label{sec:formal}
The reported formal checks are archived replays of the identified declarations under their explicit hypotheses, using Lean 4.36.0 and pinned Mathlib.

Theorem~\ref{thm:lower}, Corollary~\ref{thm:witness}, Lemma~\ref{lem:finite}, Theorem~\ref{thm:split}, and Proposition~\ref{prop:local} have the scoped formal counterparts stated above. The fixed-menu classification and matching spherical upper bound remain analytic. In particular, \code{VenRateUpper.\allowbreak smooth\_height\_moment\_correction} supplies a smooth signed real-line correction with moment and norm control. Its averaged Lagrange-grid construction does not check the particular Legendre/Riesz argument in Appendix~\ref{app:upper}, the nonnegative two-strip lift, its Jacobian, the original spherical integrals, or the final common-weight upper bound. Neither the uniform-sphere projection identification nor the characteristic PDE realization is silently added to the formal scope.

The main practical limitation is visible already in \eqref{eq:amplification}: the separating statistic can amplify errors by a factor of order $\exp[O(\log M\log\log M)]$. The results distinguish mathematical identifiability, finite-control certification, and the resources needed for accurate acquisition. They do not provide effective experimental constants or a uniform small-angle tradeoff. A cap-only or apparatus-level interpretation would require a different acquisition argument.

\paragraph{Data and code availability.}
Lean sources and verification material for the published formalizations are available at \url{https://github.com/VanGogh7777/c196-lean}.

\paragraph{AI assistance.}
The research lineage, critical review, formal proof development, source checking, and preparation of this manuscript involved substantive assistance from OpenAI language models. Mark Gladden directed the project and set its scientific scope. Formal receipts are reported only for their explicit theorem scope; automated reviews do not replace independent human evaluation.

\appendix
\section{The positive spherical lift and budget}\label{app:upper}
For the analytic upper bound, fix the angle and strengths of Proposition~\ref{prop:upper}, let $q=e^{bG_\theta}-e^{bF}$, and set
\begin{equation}\label{eq:nu}
\zeta=F_*(2q\,\sigma).
\end{equation}
It is a finite signed measure on $[0,1]$. In this appendix $\norm\zeta_{\mathrm{TV}}=|\zeta|([0,1])$ is its total variation norm.

\subsection{Regular patches realizing both signs}
For nonparallel axes, the joint projection onto the two axes has a two-dimensional elliptical interior containing a disk about zero. Choose small nonzero equal projection values and a regular hemisphere branch. The map $r\mapsto(1-r^2)^2$ has nonzero derivative there, so $(F,G_\theta)$ has a regular inverse branch through an interior point of the diagonal. This also applies at orthogonality.

In a smaller rectangle around that point, use coordinates $(t,u)=(F,G_\theta)$, so $q(t,u)=e^{bu}-e^{bt}$. Normalized spherical area has a smooth positive density $J(t,u)\dd t\dd u$. Choose intervals $V\Subset I$ and transverse intervals $U_+,U_-$ so that both product strips $I\times U_\pm$ have closures inside the regular rectangle, with
\[
\inf U_+>\sup I,\qquad \sup U_-<\inf I.
\]
Thus $q$ has the indicated strict sign on each entire strip. On compactly supported bumps there, $|q|$ and $J$ have positive lower bounds.

Choose $\eta\in C_c^\infty(I)$ nonnegative and equal to one near $\overline V$, and nonnegative $\beta_\pm\in C_c^\infty(U_\pm)$ with integral one. Define on the respective strips
\begin{equation}\label{eq:liftweights}
\chi_\pm(t,u)=\frac{\eta(t)\beta_\pm(u)}{|q(t,u)|J(t,u)}.
\end{equation}
Pull these functions back to the sphere and extend by zero outside the chart. Their supports lie strictly inside the regular strips, so the extensions are smooth and nonnegative. For every smooth height density $f$ supported in $V$, direct integration in $u$ gives
\begin{equation}\label{eq:lift}
\begin{aligned}
F_*(q\chi_+f(F)\sigma)&=f(t)\dd t,\\
F_*(q\chi_-f(F)\sigma)&=-f(t)\dd t.
\end{aligned}
\end{equation}
The chart, intervals, cutoffs and finite suprema of $\chi_\pm$ are fixed before the moment degree and budget. This realizes the corrections on the sphere, including the Jacobian; the signed-height Lean lemma does not check this step.

\subsection{An exponentially bounded moment correction}
Choose $\rho\in C_c^\infty(V)$ nonnegative and at least one on a closed interval $I_0$ of positive length. There is $C_*>1$, independent of $k$, such that every real polynomial $P$ of degree at most $k$ obeys
\begin{equation}\label{eq:extrapolation}
\norm P_{\infty,[0,1]}\le C_*^{k+1}\norm P_{L^2(\rho\dd t)}.
\end{equation}
Indeed expand in orthonormal Legendre polynomials on $I_0$. Under its affine coordinate map, $[0,1]$ lies in a fixed bounded interval $[-D,D]$. The Legendre recurrence bounds the degree-$j$ polynomial there exponentially in $j$, and normalization contributes only a polynomial factor. Cauchy--Schwarz and $\rho\ge1$ on $I_0$ give \eqref{eq:extrapolation}, after increasing $C_*$. This is an estimate of conditioning, not a numerical claim of stable extrapolation.

Represent the functional $P\mapsto-\int P\dd\zeta$ on this finite polynomial space by $p_k$ in the inner product $\int\rho Pp_k\dd t$. The two applications of \eqref{eq:extrapolation} give
\begin{equation}\label{eq:pk}
L_k:=\norm{p_k}_{\infty,[0,1]}
\le\underbrace{C_*^{k+1}}_{\text{supremum bound}}
   \underbrace{\norm\zeta_{\mathrm{TV}}C_*^{k+1}}_{\text{functional norm bound}}.
\end{equation}
Now define the actual common multiplier
\begin{equation}\label{eq:wk}
w_k=2+\rho(F)\bigl[(L_k+p_k(F))\chi_++L_k\chi_-\bigr].
\end{equation}
Both additions are nonnegative. Their fixed smooth supports and \eqref{eq:pk} give, for a fixed $C_3>1$ large enough,
\begin{equation}\label{eq:wkbound}
2\le w_k\le C_3^{k+1}.
\end{equation}
The equal offsets cancel in the signed pushforward, so
\begin{equation}\label{eq:cancel}
F_*(qw_k\sigma)=\zeta+\rho p_k\dd t,
\end{equation}
whose moments through degree $k$ vanish exactly. Positivity of $w_k$ has therefore been proved at the spherical level, rather than inferred from the signed moment correction.

\subsection{Tail estimate and the budget choice}
Both hypotheses use $w_k$, so their lower curves agree identically. Taylor expansion of the \emph{data kernel} gives, uniformly for $0\le x\le a$,
\begin{equation}\label{eq:remainder}
\left|e^{xt}-\sum_{j=0}^k\frac{(xt)^j}{j!}\right|
\le e^a\frac{a^{k+1}}{(k+1)!},\quad 0\le t\le1.
\end{equation}
Using the moment cancellation, normalization of $\sigma$, and \eqref{eq:wkbound},
\begin{equation}\label{eq:upperfull}
\begin{aligned}
\sup_{0\le x\le a}\left|\int e^{xF}qw_k\dd\sigma\right|
&\le\norm q_\infty C_3^{k+1}e^a\frac{a^{k+1}}{(k+1)!}\\
&\le\exp[-k\log k+O(k)].
\end{aligned}
\end{equation}
Take $k=\lfloor\log M/\log C_3\rfloor-1$ for sufficiently large $M$. Then $w_k\le M$ pointwise, each mass is at most $M$, and \eqref{eq:upperfull} gives Proposition~\ref{prop:upper}. The profile may vary with $M$. No finite member gives exact continuum equality in contradiction to the lower theorem.

\section{Constants in the formal lower proof}\label{app:constants}
Using \eqref{eq:finiteconstants}, put
\begin{equation}\label{eq:explicit1}
\begin{aligned}
D_*&=\log T_0-\log R_0,& N&=2/D_*+1,\\
m&=\min\{a,1\},& A_*&=1+N/m,\\
B_{\log}&=|\log A_*|+|\log T_0|+1.
\end{aligned}
\end{equation}
One choice made in the canonical proof is
\begin{equation}\label{eq:explicit2}
\begin{aligned}
L_0=\max\{e,&\ \log K_0-\log(c_0/2),\\
&\ \log J_0-\log(c_0/2)\},\\
M_0&=e^{L_0},\qquad C=NB_{\log}+1.
\end{aligned}
\end{equation}
For $M\ge M_0$, set $L=\log M$ and $k=\lceil(2/D_*)L\rceil$. Then $k\le NL$ and $\log L\ge1$. The tail is absorbed as in \eqref{eq:tailsmall}. In \eqref{eq:directlower},
\begin{equation}
\log(1+k/m)-\log T_0\le B_{\log}\log L.
\end{equation}
Together with $\log J_0-\log(c_0/2)\le L$, this yields
$\log\varepsilon\ge-(NB_{\log}+1)L\log L$.
These constants exhibit the dependencies and reproduce the proof's choice; no claim of useful numerical conditioning is attached to them. For the witness, enlarge $C$ to $C+1$ and the threshold to $\max\{M_0,e^2\}$.

\balance

\end{document}